\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs}
\usepackage[letterpaper,left=1.1in,right=1.1in,top=1.04in,bottom=1.05in,headheight=14pt,headsep=19pt,footskip=28pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,tikz}
\usepackage[unicode,bookmarksopen,colorlinks]{hyperref}
\definecolor{ink}{HTML}{173451}
\definecolor{sea}{HTML}{00685E}
\definecolor{mauve}{HTML}{854020}
\definecolor{muted}{HTML}{43566C}
\hypersetup{pdftitle={Updating Rows or Writing Tokens for Match3},pdfsubject={Deterministic call complexity for Match3},linkcolor=ink,citecolor=sea,urlcolor=sea}
\makeatletter
\def\ps@research{%
\def\@oddhead{\small\sffamily\color{muted}MATCH3\hfill Updating rows or writing tokens}%
\def\@oddfoot{\small\sffamily\color{muted}Match3\quad\textperiodcentered\quad December 2026\hfill\thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\sect}[1]{\newpage\section[#1]{\color{ink}#1}}
\newcommand{\lead}[1]{\par\smallskip{\sffamily\bfseries\color{sea}#1}\enspace}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\fl}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}

\newcommand{\Z}{\mathbb Z}

\newcommand{\refguide}[1]{\par\vfill{\color{ink!25}\hrule}\smallskip{\small\raggedright\color{muted}\textsf{\textbf{Proof guide}}\enspace #1\par}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\repourl}{https://github.com/georgevenven/Match3-Research/tree/e84c39477b8cee19325fa1ff3a65acdac42edbd2}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\begin{document}
\thispagestyle{empty}
{\sffamily\bfseries\small\color{sea} COMPUTATIONAL COMPLEXITY \quad / \quad DECEMBER 2026}\par
\vspace{10pt}
{\sffamily\bfseries\fontsize{23}{27}\selectfont\color{ink}Updating Rows or Writing Tokens\\for Match3\par}
\vspace{12pt}
{\small\textbf{Abstract.}
We compare two ways to reuse attention on Boolean Match3. One call of a tied loop updates all \(N\) input rows. One call of a deterministic writer reads the immutable input through monotonically quantized exact means and writes a token or returns an answer. For \(N<M\le N^4\) and \(2\le B\le\sqrt N\), a position-free loop with four heads, width \(12B+64\) and logarithmic scalar precision solves every row in \(21\ceil{N/B^2}+16\) calls. At the same caps any writer needs \(\Omega(N/(B\log N))\) calls even for a single fixed target. Only inputs reaching the current history need obey its precision cap. For \(M=O(N)\) a writer sending batches of digit sums attains this order. These are sequential call bounds. Local computation is unrestricted.\par}
\vspace{4pt}

{\large\bfseries\color{ink}What survives between calls?\par}
Given \(x\in\Z_M^N\), write
\[
 Y_i(x)=\ind{\exists j,k\ \ x_i+x_j+x_k=0\ \mathrm{in}\ \Z_M}.
\]
The indices may repeat. This is the reuse convention of Sanford, Hsu and Telgarsky~\cite{sht}. Consider \(x=(1,3,13,5,1)\) modulo \(17\). The first row has answer one because \(1+3+13=17\). The fourth row would need a pair summing to \(12\) modulo \(17\), which is absent. The input has two physical copies of the first value. They can carry the same state throughout a loop.

\begin{center}
\begin{tikzpicture}[font=\sffamily\small,x=.91cm,y=.70cm]
\foreach \t in {0,1,2}{
  \foreach \j/\res in {0/1,1/3,2/13,3/5,4/1}{
    \pgfmathsetmacro{\opacity}{12+12*\t}
    \draw[fill=sea!\opacity,draw=sea!65,rounded corners=1.3pt] (\j,-\t) rectangle +(0.78,.55);
    \draw[fill=ink!5,draw=ink!40,rounded corners=1.3pt] (6+\j,-\t) rectangle +(0.78,.55);
    \node[font=\footnotesize\sffamily,text=ink] at (6+\j+.39,-\t+.275){\res};
    \ifnum\t=0
      \node[font=\footnotesize\sffamily,text=ink] at (\j+.39,-\t+.275){\res};
    \else
      \node[font=\footnotesize,text=ink] at (\j+.39,-\t+.275){\(s_{\res}^{\t}\)};
    \fi
  }
  \ifnum\t>0
    \foreach \j in {1,...,\t}{
      \draw[fill=mauve!26,draw=mauve,rounded corners=1.3pt] (10+\j,-\t) rectangle +(0.78,.55);
      \node[font=\footnotesize,text=mauve] at (10+\j+.39,-\t+.275){\(w_{\j}\)};
    }
  \fi
}
\node[anchor=west,text=sea] at (0,1.1){\textbf{Tied loop}};
\node[anchor=west,text=mauve] at (6,1.1){\textbf{Visible writer}};
\node[anchor=east,text=muted] at (-.18,.25){Input};
\node[anchor=east,text=muted] at (-.18,-.75){Call 1};
\node[anchor=east,text=muted] at (-.18,-1.75){Call 2};
\node[anchor=west,text=muted] at (0,-2.68){Update five rows};
\node[anchor=west,text=muted] at (6,-2.68){Keep the input and append a token};
\end{tikzpicture}
\par\smallskip{\footnotesize\color{muted}Figure 1.\quad Copies of \(a\) share state \(s_a^t\) after call \(t\). The writer appends token \(w_t\).}
\end{center}

The writer is allowed arbitrary deterministic control and an unrestricted vocabulary. Its only way to inspect the input is a read described in Section~\ref{sec:interfaces}. In particular, the read may depend on positions. The loop receives no positions. It uses several steps to build labels from the data and reuses a single block, including the same row update, throughout the computation.

At \(B=\fl{N^{1/3}}\) the loop uses \(O(N^{1/3})\) calls, while the writer needs \(\Omega(N^{2/3}/\log N)\). The gap compares the information available on the next call. A dense loop processes all \(N\) receivers at once, so this ratio gives no running-time guarantee.

\sect{Two interfaces and a finite comparison}\label{sec:interfaces}
\lead{Loop.}
Each of the \(N\) rows is initialized from its own symbol. One call applies the same bidirectional attention block to all current rows. Its queries, keys and values are linear projections of the row states. Scores are dot products. The head outputs are summed in disjoint coordinates, then a shared function maps each row to the next state. A final row function supplies each answer. The block has no residual path, extra row, position input or external clock. The embedding, row map and decoder may depend on \(N,M,B\) and have unrestricted complexity.

\lead{Writer.}
There are \(T\) token writes followed by a final read. For fixed visible history \(w\), one read returns \(H\) heads of \(m\) scalars. Coordinate \(o\) of head \(h\) is
\begin{equation}\label{eq:writer}
 q_{h,o,w}\left(
 \frac{u_{h,o,w}+\sum_j \exp(s_{h,w}(j,x_j))\,v_{h,o,w}(j,x_j)}
      {d_{h,w}+\sum_j \exp(s_{h,w}(j,x_j))}
 \right).
\end{equation}
Here \(d_{h,w}\ge0\) and \(u_{h,o,w}\) are public given \(w\). Each \(q_{h,o,w}\) is nondecreasing and each coordinate attains at most \(2^p\) values on the promised inputs that actually reach \(w\). A deterministic function of \(w\) and the read writes one token or returns the final bit. The next call may change every table in~\eqref{eq:writer}. Only the visible history persists between reads of the immutable input.

\begin{thm}[Call comparison]\label{thm:main}
For integers \(N\ge5,\ N<M\le N^4,\ 2\le B\) assume \(B^2\le N\). Put
\[
 P=\ceil{N/B^2},\quad d=21P+16,\quad
 L=8+2\ceil{\log_2(N+M+2)},\quad b=384L+2.
\]
A tied loop with four heads, width \(12B+64\), \(b\) bits per stored scalar and \(d\) calls computes all \(Y_i\) under either rule of Section~\ref{sec:arith}. Any such writer correct for \(Y_0\) even just when \(x_0=x_{N-1}=1\) must satisfy
\[
 N\le516(T+1)Hmp .
\]
If \(H\le4,\ m\le12B+64\), then \(Bd\le5{,}267{,}328\,p(T+1)\).
\end{thm}

For unrestricted \(H,m\), let \(W_{\rm loop}=4(12B+64)bd\) and \(W_{\rm write}=(T+1)Hmp\). We also prove
\begin{equation}\label{eq:charge}
 B W_{\rm loop}\le5{,}267{,}328\,b W_{\rm write}.
\end{equation}
These products charge width, heads, calls and scalar bits. They omit description length, computation inside a read and local maps. A loop stores bounded scalars throughout its trace. A writer has only an output-level cap per coordinate. Section~\ref{sec:optimal} gives a matching writer upper bound for linear moduli.

\refguide{\code{PosFree.Model}, \code{CotModel.Read}, \code{CotModel.CotMachine} and \code{Reached.budget} define the interfaces. See \code{March.certified}, \code{CallGap.comparison}, \code{Reached.linear} and \code{Reached.call\_bound}.}

\sect{A loop that visits only candidate blocks}\label{sec:loop}
Group the \(D\) distinct residues in increasing order into \(G=\ceil{D/B}\) blocks with \(B\) ranks per block, shortening the last as necessary. All copies of a value have one rank \(j\), block \(\fl{j/B}\) and offset \(j\bmod B\). Write \(E_g\) for the largest residue in block \(g\) and put \(E_g=3M\) for \(g\ge G\). After ranking, each row sets the flag \(\ind{3x_i=0\bmod M}\), covering every homogeneous triple, including sum zero, and settling \(D=1\).

\lead{Which triples can work?}
For the two remaining ordinary sums \(U=M,2M\), put the smallest block index last. Write the three block indices as \((a+s,c+s,s)\), with \(0\le a,c<G\). Define
\[
 f_{a,c}(s)=E_{a+s}+E_{c+s}+E_s,\qquad
 k_U(a,c)=\min\{s\ge0:f_{a,c}(s)\ge U\}.
\]
The sentinel makes the minimum well defined. A witness must occur at this very step. Its three block maxima sum to at least \(U\), while at any previous step each maximum is strictly smaller than the corresponding witness value.

\begin{lem}[Moving a crossing]\label{lem:move}
Incrementing \(c\) leaves \(k_U(a,c)\) unchanged or lowers it by one.
\end{lem}
\begin{proof}
Monotonicity of the maxima gives \(f_{a,c}(s)\le f_{a,c+1}(s)\le f_{a,c}(s+1)\). The first inequality prevents an increase. The second precludes a decrease by more than one. At a positive current crossing \(s\), testing \(E_{a+s-1}+E_{c+s}+E_{s-1}\ge U\) decides which case occurs.
\end{proof}

\lead{Assigning the searches.}
If \(D\ge2\), each rank \(j<D-1\) takes a strip
\[
 a=j\bmod G,\qquad c_0=2P\fl{j/G},\qquad c=c_0+t,\quad 0\le t<2P .
\]
Since \(D\le N\le PB^2\), we have \(G\le BP\). For any \(a,c<G\) take \(k=\fl{c/(2P)}\), \(j=a+Gk\). If \(G\le2\), \(k=0\) and \(j<D-1\) since \(D\ge2\) and a second block needs \(B+1\) values. For \(G\ge3\), \(2Pk\le c<BP\) gives \(2k<B\), hence \(3(k+1)\le2B\) (check \(B=2\) directly and use \(k+1\le(B+1)/2\) otherwise). Thus
\[
 j+1\le G(k+1)\le (G-1)B<D .
\]
Rank \(D-1\) remains available to supply a reference during delivery. This spare rank is one of the input values. It needs no additional row.

\lead{Why duplication is harmless.}
Each worker marks all three slots of a witness. When a block repeats, the same slot can be used more than once, consistent with reuse. Multiple rows sharing a worker rank produce identical flags. Their logical OR is the same bit, so the construction has no need to divide a witness count by the worker multiplicity.

\refguide{The combinatorial steps are \code{March.unique}, \code{March.crossing\_move}, \code{March.advance\_eq}, \code{March.groups\_bound} and \code{March.jobs}.}

\sect{Implementing the schedule with four tied heads}\label{sec:arith}
Set \(R=2^L\), \(S=R^{192}\), \(Q(y)=\fl{Sy}/S\). For real scores \(s_j\) and values \(v_j\), use either one final floor of the exact softmax mean, or unshifted internal floors
\[
 e_j=Q(\exp s_j),\qquad Z=\sum_j e_j,\qquad
 \sum_j Q(Q(e_j/Z)v_j).
\]
Every head used for a read has a sender at score zero. Score a label \(u\) against key \(k\) by
\[
 (-192Lu^2,384Lu,-192L)\cdot(1,k,k^2)=-192L(u-k)^2 .
\]
A sender using the zero vector instead of \((1,k,k^2)\) scores zero on every query. For payloads in \([0,R]\), either primitive is within \(1/(4R)\) of the selected mean. Indeed the off-class exponentials are below \(1/S\). Under internal floors the selected probabilities lose at most \(1/S\) each, plus one product tick per row. Under output rounding the extra mass and denominator perturbation cost at most \(2NR/S\), followed by one tick.

For a slot containing symbol \(x\), transmit a marker and that marker times \(x\). For an occupied slot the ideal means are \(d_0\ge1/N\) and \(v=xd_0\). Detect presence by \(N\widehat d_0>1/2\). At occupied slots \(\widehat d_0>1/(2N)\), hence
\[
 |\widehat v/\widehat d_0-x|< N(1+M)/(2R)<1/2.
\]
An empty slot has ideal marker zero. Round an occupied ratio to recover the residue. The same marker test detects a positive flag.

\lead{Ranking in \(8P+16\) calls.}
Use \(J=4(P+2)\) base-\(B\) digits since \(M\le N^4\le(PB^2)^4\le B^J\), using \(P\le2^P\le B^P\). Initially only the population register is nonzero, at \(N\). At each prefix, multiply the \(B\) child means by its population and round. After \(J\) calls the row knows its multiplicity \(n_x\). Repeat from the root, also sending each indicator times \(\fl{(N+1)/n_x}\). For \(r\) distinct symbols the weighted total is \(r(N+1)\) minus remainders summing to at most \(N\). Ceiling division by \(N+1\) gives \(r\). Sum child counts at the root for \(D\) and smaller sibling counts on the path for rank. Set both crossings to \(G\) and the flag as in Section~\ref{sec:loop}.

\lead{Initializing in \(P\) calls.}
For \(t=0,\ldots,P-1\), examine all \(s<G\) congruent to \(t\bmod P\). There are at most \(B\). For each shift \(u\in\{a,c_0,0\}\) use a different head with query \((u+t)\bmod P\). Senders in block \(g\) use key \(g\bmod P\), and its last rank sends the endpoint marker and value in slot \(\fl{g/P}\). The lookup for \(g=u+s\) now gives \(E_g\). For \(g\ge G\) the decoder returns \(3M\) and empty residue classes query class zero. Accumulate both initial crossings by taking minima.

\refguide{\code{MeanOps.error}, \code{March.digit\_cover}, \code{March.firstState}, \code{March.rank\_path}, \code{March.scan\_path} and \code{March.level\_budget}.}

\sect{Delivery, tied weights and an example}\label{sec:delivery}
For each \(U\in\{M,2M\}\) run \(2P\) iterations. A worker inspects the current offset \(c=c_0+t\) in three calls.

\lead{Advance.}
If the current crossing \(s\) is positive, fetch the three endpoint values in Lemma~\ref{lem:move} by three simultaneous reads. Save the next crossing, retaining the current one. The decision to decrement uses integer endpoints. At zero use a dummy read and keep the crossing zero.

\lead{Inspect.}
The three active heads read blocks \(a+s,c+s,s\) by equality, with a marker and a symbol in the columns for each offset. Invalid blocks are decoded as empty. In the local map, check every triple of occupied slots from these three lists. If its sum is \(U\), mark each participating slot in the corresponding flag vector. This step can inspect \(B^3\) triples. Its local cost is excluded from our measure.

\lead{Deliver.}
Send one flag vector per head with the destination block as the key label. Each input row queries its own block. Every copy of the spare rank has zero key vector and zero payload, so every receiver has at least one selected sender. Other invalid destinations use label \(G\). By the marker test, a receiver detects any flag at its own slot. Take the logical OR with the accumulated answer, advance to the saved crossing and clear the temporary flags.

Every new positive answer has an actual witness. Conversely the first-crossing argument and the assignment of strips place each ordinary nonzero witness in a visited triple of blocks. Marking every member delivers the result to the target even when it did not supply the smallest block. Together with the initial flag this proves all-row correctness.

\lead{One block.}
The fourth head copies the current symbol, counter, seven registers (population, multiplicity, rank, diversity, two crossings and a saved successor), answer bit and \(3B\) flags by equality on the symbol. Identical symbols start equal and stay equal, so rounding recovers every integer field. A single row-local function recovers the state, acts according to the counter and prepares the next query, key and value fields. The row stores the counter, so no parameter depends on the step. The loop uses
\[
 2J+P+2(2P)3=21P+16
\]
calls. Each head receives three query coordinates, three key coordinates and \(10+3B\) value coordinates. Disjoint routing gives width \(4(6+10+3B)=12B+64\). The scale obeys \(R\ge\max(4N(M+2),37N)\), so the counter and payloads fit. The checked trace bound places every stored scalar in \(\{z/S:z\in\Z,\ |z|\le2^{384L}\}\), of size at most \(2^{384L+2}\).

\lead{An instance.}
With \(N=64,B=4\), each strip covers eight offsets. Ranking takes 48 calls, initialization four and the two scans 48, for 100 applications of a width-112 block. Section~\ref{sec:consequences} compares this schedule with an explicit writer at \(M=128\).

\refguide{\code{March.votePacket}, \code{March.lap\_path}, \code{March.achieved\_iff}, \code{March.compile\_schedule}, \code{March.complete\_path} and \code{March.certified}.}

\sect{The writer must learn an intersection}\label{sec:writer}
Put \(r=\fl{(N-3)/2}\). Alice and Bob hold strings \(a,c\in\{0,1\}^r\). Set the first and last rows to one, and initially put ones in every other row. For \(1\le j\le r\) make the following changes.
\[
 x_j=j+1\ \text{ if }a_j=1,\qquad
 x_{r+j}=M-2-j\ \text{ if }c_j=1 .
\]
These rows lie strictly between the two ends. The target value is one. All symbols lie in \([1,M-3]\), so a hit requires an ordinary pair sum of \(M-1\). A filler would need \(M-2\), which is absent. Two low tags sum to at most \(2(r+1)\le N-1<M-1\). Two high tags sum to at least \(2(M-2-r)\ge M\). A low and a high tag give \(M-1\) precisely at equal indices. Thus \(Y_0=1\) if and only if the two strings have a common one.

\lead{Charging only executed reads.}
The original writer theorem~\cite{archive} caps the range of each read, with its history fixed, on \emph{all} promised inputs. The cap in Section~\ref{sec:interfaces} applies just to those inputs reaching the history. To pass from our condition to the original one, fix a history, head and coordinate and let \(S_0\) be its set of attained outputs there. For nonempty \(S_0\), postcompose the quantizer with
\[
 c(y)=\max\bigl(\{\min S_0\}\cup\{v\in S_0:v\le y\}\bigr).
\]
This nondecreasing function fixes \(S_0\) and takes values only there. If \(S_0\) is empty use a constant. Apply the change to every write and the final read. Induction on transcript length preserves every reached answer and token on the promise. The new reads have at most \(2^p\) outputs per coordinate even off the path.
\lead{From a read to comparisons.}
At any fixed history, split the denominator and numerator of~\eqref{eq:writer} into Alice's, Bob's and public terms. A threshold test is equivalent to
\[
 \frac{A+B'+u}{C+D'+d_0}\ge t
 \quad\Longleftrightarrow\quad
 A-tC\ge tD'-B'+td_0-u .
\]
One comparison of private real numbers suffices. For the finite family, each nonempty upper interval of attained output ranks has a least qualifying input mean. This threshold works on the whole family. Binary search recovers the coordinate in at most \(p\) comparisons. Ties are allowed.

Both parties now know the answer to every coordinate, so they can reproduce the next written token and determine the next read. No message is needed to specify the transcript. Induction over the \(T\) writes and the final answer gives a comparison tree of depth \(h\le(T+1)Hmp\). This simulation would need a new argument if the writer could reread input-dependent states computed separately at the original rows.
\refguide{\code{AllEncoding.correct}, \code{CotMatch3.xs\_fixedEnds}, \code{Reached.extend}, \code{Reached.normalize} and \code{CotModel.CotMachine.reduction}.}
\sect{The comparison bound and its constants}\label{sec:comparison}
The asymptotic real-comparison bound follows from Chattopadhyay, Lovett and Vinyals~\cite[Lemmas~3.5 and~3.7]{clv}. We give the constants. For an \(a_0\)-by-\(c_0\) rectangle with \(z\) disjoint pairs and a correct tree of depth \(h\),
\[
 z^9\le16^r100^{9h}(a_0c_0)^5 .
\]
Induct on depth, then on \(a_0\). If \(a_0c_0\le2^r\), use \(z\le a_0c_0\). At a constant leaf with any disjoint pairs, the whole rectangle is disjoint. Union is injective there, since two different decompositions of one union give an intersecting crossed pair. Thus the rectangle has size at most \(2^r\).

Suppose the inequality fails. Then \(a_0\ge2\). For a comparison \(f\ge g\), sort Alice's scores \(f\) and split them into balanced halves, breaking ties by order. Let \(w\) be the last lower score. Split Bob's scores at \(g\le w\) versus \(g>w\). The upper--lower and lower--upper rectangles have known first answers. Induction on depth bounds each by strictly fewer than \(z/100\) disjoint pairs.

Each remaining rectangle has fewer Alice inputs. For side fractions \(u,v\), induction at the same depth bounds its mass by \(z(uv)^{5/9}\). Since \(uv\le2/3\), this is at most \(0.49z(u+v)\). Indeed \((uv)^{5/9}\le(2/3)^{1/18}(u+v)/2\). The sums \(u+v\) total two over these two rectangles. The four masses add to less than \(z\), a contradiction.

At the root \(a_0=c_0=2^r,\ z=3^r\), so \((19683/16384)^r\le100^{9h}\). Since \((19683/16384)^{256}>100^9\), we get \(r\le256h\). As \(r\ge1\), a correct tree has \(h\ge1\). We get
\[
 N\le2r+4\le516h\le516(T+1)Hmp .
\]

\lead{Matching the task.}
The loop uses natural representatives in \([0,M)\) and the writer uses residues in \(\Z_M\). For any row \(i\), the test \((x_i+x_j+x_k)\bmod M=0\) on representatives is equivalent to equality to zero in \(\Z_M\). Thus at row zero on the fixed-ends family the loop computes precisely the predicate used in the reduction. The loop also solves all remaining rows on arbitrary inputs.

\lead{Finite inequalities.}
Since \(B^2\le N\) and \(d=21\ceil{N/B^2}+16\), we have
\[
 dB^2\le21(N+B^2)+16B^2\le58N.
\]
When \(H\le4\) and \(m\le12B+64\le44B\), substitute the writer bound to get
\[
 dB^2\le 58\cdot516\cdot4\cdot44\, Bp(T+1).
\]
Cancelling \(B\) proves Theorem~\ref{thm:main}. With arbitrary writer dimensions, \(BW_{\rm loop}\le176 b\,dB^2\le176\cdot58\cdot516\,bW_{\rm write}\), proving~\eqref{eq:charge}.
\refguide{\code{GT.cap}, \code{GT.lower}, \code{CotMatch3.linear}, \code{CallGap.same\_task}, \code{CallGap.schedule}, \code{CallGap.calls} and \code{CallGap.charge}.}
\sect{A writer that attains the bound for linear moduli}\label{sec:optimal}
We now give a constructive use of the unrestricted visible history. A read can collect several integer sums at once. The decoder can use those sums to recover the histogram without knowing any row positions.

\begin{thm}[Digit sums]\label{thm:upper}
Let \(\lambda=\ceil{\log_2(N+1)}\) and \(m\ge1\). With the target symbol fixed at one, a one-head writer of width \(m\), precision \(2\lambda\) and
\[
 T+1=\ceil{\frac{2(N+M)}{\lambda m}}
\]
calls, including the final read, computes \(Y_0\) on the fixed-ends family. Its reads are position-free. A second head allows arbitrary inputs with the same number of calls and precision \(\max(2\lambda,\ceil{\log_2 M})\).
\end{thm}
\begin{proof}
The number of length-\(N\) histograms is \(J=\binom{N+M-1}{N}<2^{N+M}\). Choose \(M\) independent uniform integer weights \(w_a\in[0,2^{2(N+M)})\). Two distinct histograms have equal sums only if one weight, at a symbol of differing multiplicity, takes a single prescribed value once the others are fixed. Since \(J^2<2^{2(N+M)}\), a union bound gives one table that separates all histograms. Fix it in advance.

Represent each weight by \((T+1)m\) digits in base \(b_0=2^\lambda\), padding with zeros. In call \(r\), starting at zero, send its digits numbered \(rm,\ldots,rm+m-1\) as the value vector. Use zero scores, zero public terms and the quantizer \(q(z)=\max(0,\fl{Nz})\). Each output is the sum \(s_j\) of the corresponding digits, at most \(N(b_0-1)<2^{2\lambda}\).

For each of the first \(T\) reads write one token specifying this whole vector. The transcript length selects the next batch. The history and the final read now determine \(\sum_j b_0^j s_j=\sum_i w_{x_i}\), even with carries. A finite lookup can recover the histogram and test whether its support contains \(a\) and \(-1-a\) for some \(a\), allowing equality.

For an unknown target, the second head sends \(x_j\ind{j=0}\) using integer representatives, zero scores and the same quantizer. This recovers \(x_0\) in the final call. Use \(-x_0-a\) in the lookup. Only this head needs the public index.
\end{proof}

The separating table uses the familiar \(B_N\) property~\cite{sidon} and the counting argument in~\cite{bucket}. The large weights occur only in the proof. The read tables use small digits. The decoder and vocabulary may be large.

\refguide{\code{DigitSketch.short\_table}, \code{DigitSketch.exists\_table}, \code{DigitWriter.observe}, \code{DigitWriter.bits}, \code{DigitWriter.trace}, \code{DigitWriter.recover}, \code{DigitWriter.upper}, \code{TargetWriter.target} and \code{TargetWriter.upper}.}

\sect{Where the gap grows}\label{sec:consequences}
\begin{cor}[Optimal writer calls]\label{cor:optimal}
Fix an integer \(C>1\). For \(N<M\le CN,\ 2\le B\le\sqrt N\), under caps \(H\le4,\ m\le12B+64,\ p\le b\) of Theorem~\ref{thm:main}, the minimum number of calls to compute \(Y_0\) is
\[
 \Theta_C\bigl(N/(B\log N)\bigr).
\]
This holds both on the fixed-ends family and on all inputs.
\end{cor}
\begin{proof}
Theorem~\ref{thm:main} applies for sufficiently large \(N\), with \(b=O_C(\log N)\). It suffices for the lower bound to restrict the input. For the upper bound use Theorem~\ref{thm:upper} at \(m=12B+64\). Its precision fits under \(b\). The ceiling contributes at most one extra call and \(N/(B\log N)\) tends to infinity uniformly for \(B\le\sqrt N\).
\end{proof}
\begin{cor}[Fixed power of width]
For fixed \(0<\alpha\le1/2\), take \(B=\fl{N^\alpha}\) for sufficiently large \(N\). The loop needs \(O(N^{1-2\alpha})\) calls. A writer with \(H\le4,\ m\le12B+64\) and \(p=O(\log N)\) needs \(\Omega(N^{1-\alpha}/\log N)\) calls. At \(\alpha=1/2\) the loop has constant depth.
\end{cor}
\begin{proof}
We have \(B=\Theta(N^\alpha)\), \(B^2\le N\) and \(b=O(\log N)\) because \(M\le N^4\). Substitute into the two bounds. In particular the ratio of writer calls to loop applications grows at least as \(N^\alpha/\log N\).
\end{proof}
The loop performs \(4N^2d\) ordered query--key evaluations if run densely. A writer can operate on one receiver per call. The gap concerns sequential access under these two interfaces, with the local computations in both models left unpriced.

\lead{A finite check on the interpretation.}
At \(N=64,\ B=4,\ M=128\), the loop of Section~\ref{sec:delivery} uses \(100\) calls. With \(\lambda=7\), only \(\ceil{384/7}=55\) digit sums are required, all within the writer's width of \(112\). The final read alone suffices. No token needs to be written. The asymptotic comparison gives no advantage at this size.

\lead{Beyond linear moduli.}
The lower bound still holds for every \(M>N\). The digit construction becomes expensive as \(M\) grows. At \(M=N^4\) a simpler writer can read \(m\) individual symbols per call by using the public indices and the second-head construction with one chosen index per coordinate. This gives \(\ceil{N/m}\) calls at \(\ceil{\log_2 M}\) bits, leaving a logarithmic gap under the displayed caps.
\lead{An explicit comparison.}
For \(N\ge5\) and \(M\le N^4\), \(N+M+2\le(N+1)^4\), so \(b\le3074+3072\lambda\le4097\lambda\). Both precisions of Theorem~\ref{thm:upper} fit under \(b\). For \(M\le CN\) let \(s\) count the calls of its two-head writer at width \(m_0=12B+64\). Any competing writer within the caps, even on the fixed-ends family, satisfies
\[
 (s-1)\lambda m_0<2(N+M)\le2(1+C)516(T+1)4m_0\cdot4097\lambda .
\]
Cancelling gives \(s\le4128\cdot4097(1+C)(T+1)\) by integrality. The large constant explains why the order estimate alone gives little numerical guidance.

\refguide{\code{OptimalWriter.levels}, \code{OptimalWriter.fits}, \code{OptimalWriter.restrict} and \code{OptimalWriter.compare}.}

\sect{Related results and verification}\label{sec:scope}
\lead{Source of the results.}
The loop and original writer lower bound come from \emph{Where Match3 Stores Its Work}~\cite{archive}. We align their predicates and costs, relax the precision hypothesis and give the matching writer upper bound for linear moduli. The companion paper \emph{Position-Free Match3 Counting by Input Diversity} uses the same digit lemma for a one-layer network.

\lead{Relation to other models.}
Sanford, Hsu and Telgarsky~\cite{sht} study Match3 depth. Giannou et al.~\cite{giannou} program a looped transformer. Xu and Sato~\cite{xu} compare visible and latent reasoning. Here a loop can revise every row. A writer learns only what its reads reveal.

Tomlinson et al.~\cite{bapo} prove a linear token bound at constant bandwidth in BAPO-CoT, for a final target and distinct earlier witnesses modulo \(n^2\). We use a first-row target, allow repeated indices and prove the lower bound for any \(M>N\). Our precision cost comes from the attainable levels of quantized attention means.

\lead{Limits.}
The bounds give no growing separation at constant width and logarithmic precision. They do not address randomized writers, recomputing states at the original rows, or general language models with several layers per token.

\lead{Verification.}
OpenAI Codex wrote and reviewed this synthesis and formalized the comparison and extensions. The guides name Lean 4.24.0 declarations, including files outside the pinned repository. The asymptotic deductions and literature comparisons are in the text.

\end{document}